\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{tikz}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Nagaoka's (1966) Ferromagnetism Survives Finite Repulsion at Positive Hole Density},
  pdfauthor={Dave Goel}
}

\newcommand{\up}{\uparrow}
\newcommand{\dn}{\downarrow}
\newcommand{\cd}{c^{\dagger}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Xis}{\Xi}
\newcommand{\Smax}{S_{\max}}
\newcommand{\TT}{\mathbb T}
\DeclareMathOperator{\Kin}{K}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Nagaoka ferromagnetism at finite repulsion]{Nagaoka's (1966) Ferromagnetism Survives Finite Repulsion at Positive Hole Density}
\author{Dave Goel}
\subjclass[2020]{Primary 82B10; Secondary 82D40, 81V74}
\keywords{Hubbard model, Nagaoka ferromagnetism, saturated ferromagnetism, finite repulsion, positive density of holes, t-J model, antiferromagnetic exchange}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_nagaoka_ferromagnetism_finite_repulsion/tree/v1}{January 5, 2027, 13:26 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JDNLG.TVSMX}{mathpreprints.org/JDNLG.TVSMX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1966 Nagaoka proved that one hole makes the half-filled Hubbard model ferromagnetic when the repulsion $U$ between the electrons is infinite.
Tasaki wrote in 1998 that it was still not known whether this extends to finite repulsion and a positive density of holes.
We prove that it does at small hole density, uniformly in the volume.
For $d=2,3$ there are constants $C,\delta_0>0$ such that on every even periodic box of volume $V=L^d$, with $h$ holes, density $\delta=h/V\le\delta_0$ and $h\ge(4^d+1)\sqrt V$, and for every
$U\ge C\,|t|\,\delta^{-(d+2)/d}$, every ground state of the nearest-neighbor Hubbard model has maximal total spin $(V-h)/2$ and no doubly occupied site.
The power of $\delta$ is optimal: if $U$ is below a smaller constant times $|t|\,\delta^{-(d+2)/d}$ and $\delta$ is small, then no ground state has maximal total spin.
At $U=\infty$ the ferromagnetism at small positive hole density is a recent theorem of Misaki. Our proof has two steps.
An exact inequality compares the Hubbard model with the infinite-$U$ model plus a weak attraction between neighboring electrons in a spin singlet.
We then show that Misaki's proof tolerates such an attraction up to a small constant times $\delta^{(d+2)/d}$. This step is a modification of Misaki's formal proof.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (\href{https://mathpreprints.org/JDNLG.TVSMX}{mathpreprints.org/JDNLG.TVSMX} and \href{https://github.com/david44hello/paper_nagaoka_ferromagnetism_finite_repulsion/tree/main/timestamps}{DigiCert/Bitcoin proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-05} --- v1: \href{https://github.com/david44hello/paper_nagaoka_ferromagnetism_finite_repulsion/tree/v1}{GitHub} 13:26 UTC
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_nagaoka_ferromagnetism_finite_repulsion/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\subsection{The question}
The Hubbard model \cite{Hubbard63} is the simplest model of electrons in a crystal that repel each other. Electrons hop between neighboring sites with amplitude $t$, and two electrons on the same site cost the energy $U$.
The repulsion does not depend on the spin. Can it nevertheless make all spins parallel? With one electron per site it cannot: on an even periodic box the ground state has total spin zero for every finite $U>0$ \cite{Lieb89}.
In 1966 Nagaoka \cite{Nagaoka66}, after related work of Thouless \cite{Thouless65}, proved that a single hole changes this completely. At $U=\infty$ the energy of the moving hole is lowest when all spins are parallel, and the ground states have the largest possible total spin.

This theorem is about an ideal case in two respects: the repulsion is infinite, and there is one hole, not a positive density of them. Tasaki wrote in 1998 \cite[Section 6.3]{Tasaki98b}: ``It is desirable to extend Nagaoka's ferromagnetism to systems with a finite $U$ and with a finite density of holes. Although more than thirty years have passed since Nagaoka's and Thouless's papers, it is still not known if such extensions are possible.'' (See also \cite[Section 4.4]{Tasaki98}.)
At finite $U$ two effects compete. The holes gain kinetic energy when the spins are parallel, but electrons on neighboring sites gain an exchange energy of order $t^2/U$ when they form a singlet, and there are many more such bonds than holes.
For fixed $U$ and very small hole density the exchange wins, and the ferromagnet is lost (Proposition~\ref{prop:optimal}). Experiments have seen Nagaoka's effect in a plaquette of four quantum dots \cite{Dehollain20} and around particle dopants in a triangular optical lattice \cite{Lebrat24}. In experiments the repulsion is always finite.

At $U=\infty$ Misaki \cite{Misaki} recently proved that all ground states have maximal total spin at small positive hole density, and lists finite repulsion among the cases that are not settled there \cite[Section 8.2]{Misaki}.
In this paper we prove that the ferromagnetism survives finite repulsion at small hole density, and we find, up to a constant factor, how large the repulsion has to be when the holes become rare. Figure~\ref{fig:map} shows what was known about the total spin and what is new.
Our paper builds on Misaki's: Section~\ref{sec:exchange} carries an exchange term through Misaki's proof. The step from finite repulsion to the infinite-$U$ model in Sections~\ref{sec:hops} to \ref{sec:comparison} is new. Proposition~\ref{prop:optimal} uses a known comparison of energies. New is that it holds in every even box with $L\ge4$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=6.1cm,y=4.1cm,font=\footnotesize]
\definecolor{mapgreen}{HTML}{2E8B57}
\definecolor{mapblue}{HTML}{3B6FB6}
\begin{scope}
\fill[gray!14] (0,0) rectangle (1,1);
\fill[mapblue!16] plot[domain=0:0.845,samples=40] (\x,{1.4*\x*\x}) -- (0,1) -- cycle;
\draw[mapblue,dashed,semithick] plot[domain=0:0.845,samples=40] (\x,{1.4*\x*\x});
\draw[->] (0,0) -- (1.07,0) node[below] {$\delta$};
\draw[->] (0,0) -- (0,1.09) node[right] {$\abs t/U$};
\draw[mapgreen,line width=2.6pt] (0.05,0) -- (0.9,0);
\fill[mapgreen] (0,0) circle[radius=2.6pt];
\node[below,align=center] at (0.0,-0.03) {one hole\\\cite{Nagaoka66}};
\node[below,align=center] at (0.47,-0.03) {maximal spin at $U=\infty$\\\cite{Misaki}};
\node[align=center] at (0.33,0.72) {not maximal, in the\\limit of large $V$\\and small $\delta$\\\cite{Goel2026b,Goel2026bI,Goel2026d}};
\node at (0.78,0.3) {open};
\node[above] at (0.5,1.1) {\textbf{Known before}};
\end{scope}
\begin{scope}[xshift=7.9cm]
\fill[gray!14] (0,0) rectangle (1,1);
\fill[mapblue!16] plot[domain=0:0.845,samples=40] (\x,{1.4*\x*\x}) -- (0,1) -- cycle;
\fill[mapblue!42] plot[domain=0:0.62,samples=40] (\x,{2.6*\x*\x}) -- (0,1) -- cycle;
\fill[mapgreen!45] plot[domain=0:0.9,samples=40] (\x,{0.8*\x*\x}) -- (0.9,0) -- cycle;
\draw[mapblue,dashed,semithick] plot[domain=0:0.845,samples=40] (\x,{1.4*\x*\x});
\draw[mapblue,thick] plot[domain=0:0.62,samples=40] (\x,{2.6*\x*\x});
\draw[mapgreen!80!black,thick] plot[domain=0:0.9,samples=40] (\x,{0.8*\x*\x});
\draw[->] (0,0) -- (1.07,0) node[below] {$\delta$};
\draw[->] (0,0) -- (0,1.09) node[right] {$\abs t/U$};
\draw[mapgreen,line width=2.6pt] (0.05,0) -- (0.9,0);
\fill[mapgreen] (0,0) circle[radius=2.6pt];
\node[align=center] at (0.235,0.74) {\textbf{not maximal}\\Prop.~\ref{prop:optimal}};
\node[align=center] at (0.705,0.125) {\textbf{maximal spin}\\Thm.~\ref{thm:main}};
\node at (0.9,0.82) {open};
\node[below,align=center] at (0.47,-0.03) {all curves: $\abs t/U=\mathrm{const}\cdot\delta^{(d+2)/d}$};
\node[above] at (0.5,1.1) {\textbf{With this paper}};
\end{scope}
\end{tikzpicture}
\caption{The total spin of the ground states at small hole density $\delta$, drawn for $d=2$ and not to scale. The bottom line is infinite repulsion.
Left: what was known about the total spin. Phase separation excludes maximal spin in the blue region, where $U$ is below the dashed curve $U=c_*\abs t\,\delta^{-(d+2)/d}$, in the limit of large $V$ and small $\delta$ with $U\delta^{(d+2)/d}/\abs t$ tending to a positive number, see Section~\ref{sec:earlier}.
Right: in the green region every ground state has maximal total spin, if there are at least $(4^d+1)\sqrt V$ holes. In the dark blue region no ground state has maximal total spin, for any number of holes $h\ge1$ and in every even box with $L\ge4$. Light blue is as on the left, and gray is open. Numbers of holes between $2$ and $(4^d+1)\sqrt V$ are not drawn separately, see Remark~\ref{rem:holes}.}
\label{fig:map}
\end{figure}

\subsection{Results}
We prove three results.
\begin{itemize}[leftmargin=1.4em]
\item \textbf{Nagaoka ferromagnetism at finite repulsion and positive hole density} (Theorem~\ref{thm:main}).
We answer the question above with yes for the nearest-neighbor model in two and three dimensions, on even periodic boxes, at small hole density, for at least $(4^d+1)\sqrt V$ holes and for $U\ge C\,\abs t\,\delta^{-(d+2)/d}$.
\item \textbf{The repulsion that is needed, up to a constant} (Theorem~\ref{thm:main} and Proposition~\ref{prop:optimal}). For these numbers of holes the threshold is of order $\abs t\,\delta^{-(d+2)/d}$.
\item \textbf{Stability against exchange} (Theorem~\ref{thm:exchange}). In the infinite-$U$ model an antiferromagnetic exchange of strength up to a constant times $\delta^{(d+2)/d}$ does not change the ground states at all.
\end{itemize}

Let $\TT=(\mathbb Z/L\mathbb Z)^d$ with $L$ even, and $V=L^d$. The Hubbard model is
\begin{equation}\label{eq:hubbard}
H_{t,U}=t\sum_{\langle x,y\rangle}\sum_{s=\up,\dn}\bigl(\cd_{xs}c_{ys}+\cd_{ys}c_{xs}\bigr)+U\sum_x n_{x\up}n_{x\dn},
\qquad n_{xs}=\cd_{xs}c_{xs},
\end{equation}
where $\langle x,y\rangle$ runs over nearest-neighbor bonds, and $\cd_{xs}$ and $c_{xs}$ create and annihilate an electron with spin $s$ at the site $x$. Let $n_x=n_{x\up}+n_{x\dn}$, and let $\mathbf S_x=\frac12\sum_{s,s'}\cd_{xs}\boldsymbol\sigma_{ss'}c_{xs'}$ be the spin at $x$, where $\boldsymbol\sigma$ are the Pauli matrices. A state has total spin $S$ if it is an eigenvector of $\bigl(\sum_x\mathbf S_x\bigr)^2$ with eigenvalue $S(S+1)$. We fix the number of electrons to $V-h$ and call $h$ the number of holes and $\delta=h/V$ the hole density. The largest possible spin is $\Smax=(V-h)/2$.

\begin{theorem}\label{thm:main}
Let $d\in\{2,3\}$. There are constants $C>0$ and $\delta_0\in(0,1)$ such that the following holds for every even $L$, every $h$ with $(4^d+1)\sqrt V\le h\le\delta_0V$, every $t\ne0$ and every
\[U\ \ge\ C\,\abs t\,\delta^{-(d+2)/d}.\]
Every ground state of $H_{t,U}$ with $V-h$ electrons has total spin $\Smax$ and contains no doubly occupied site.
\end{theorem}

The ground states are therefore exactly the spin multiplets of ground states of free spinless fermions. They do not depend on $U$.

The power of $\delta$ cannot be improved.
\begin{proposition}\label{prop:optimal}
Let $d\in\{2,3\}$. There are constants $c>0$ and $\delta_1\in(0,1)$ such that the following holds for every even $L\ge4$, every $h$ with $1\le h\le\delta_1V$, every $t\ne0$ and every
\[0\ \le\ U\ \le\ c\,\abs t\,\delta^{-(d+2)/d}.\]
No ground state of $H_{t,U}$ with $V-h$ electrons has total spin $\Smax$.
\end{proposition}
The proof in Section~\ref{sec:below} compares the exchange energy of a region without holes with the cost of compressing the holes, as Visscher \cite{Visscher74} and Emery, Kivelson and Lin \cite{EKL90} did.
For large volume and small hole density the power already follows from the results on phase separation in \cite{Goel2026b,Goel2026bI}, see Section~\ref{sec:earlier}. Proposition~\ref{prop:optimal} holds in every even box with $L\ge4$, for every $h$ with $1\le h\le\delta_1V$ and for all $U$ down to $0$.

\begin{remark}[Number of holes]\label{rem:holes}
The lower bound on $h$ comes from \cite{Misaki}. In two dimensions some lower bound is necessary: on even square tori with two holes the ground states do not have maximal spin, for any $U$ \cite{Suto91,MisakiTwo}.
\end{remark}

\subsection{Earlier results}\label{sec:earlier}
At $U=\infty$, Nagaoka \cite{Nagaoka66} treats one hole and Misaki \cite{Misaki} a positive density of holes.
For finite $U$ and positive hole density, our earlier paper \cite{Goel2026d} proves ferromagnetism on the scale of the holes. There is an explicit constant $c_*$, given by the energy density of the Heisenberg antiferromagnet, with the following property.
If $U\ge(1+\zeta)c_*\abs t\,\delta^{-(d+2)/d}$ with a fixed $\zeta>0$, then in the limit of large volume and small $\delta$ the averaged correlation $\frac1V\sum_x\langle\mathbf S_x\cdot\mathbf S_{x+y}\rangle$ in ground states tends to its largest value $\frac14$, uniformly for $0<\abs y\le\ell\delta^{-1/d}$ with any fixed $\ell$.
If $U\delta^{(d+2)/d}/\abs t$ has a limit in $(0,c_*)$, then the ground states separate into a ferromagnet, which contains the holes, and an antiferromagnet without holes, up to a vanishing fraction \cite{Goel2026b,Goel2026bI,Goel2026d}. A first result on the coexistence of the two phases is in \cite{Goel2026a}.
These results have the sharp constant, but they are averages on the scale $\delta^{-1/d}$ and do not exclude that the direction of the spins turns on larger scales. Below $c_*$ the phase separation excludes maximal total spin in this limit, but above $c_*$ these results do not show that the total spin is maximal.
Theorem~\ref{thm:main} gives the largest total spin for every ground state, in every finite even box with at least $(4^d+1)\sqrt V$ holes, with a constant $C$ that is not sharp.

\subsection{The projected model with exchange}
Let $\mathcal H_h$ be the space of states with $V-h$ electrons and no doubly occupied site, and $P$ the projection on it. Let $H_\infty=PTP$, where $T$ is the hopping in \eqref{eq:hubbard} with $t=1$. For a bond $b=\{x,y\}$ let $P_b$ be the
projection on states in which $x$ and $y$ are both singly occupied and form a spin singlet, $P_b=n_xn_y(\tfrac14-\mathbf S_x\cdot\mathbf S_y)$ on $\mathcal H_h$. For $k\ge0$ put
\begin{equation}\label{eq:Hk}
H_k=H_\infty-k\sum_bP_b .
\end{equation}

\begin{theorem}\label{thm:exchange}
Let $d\in\{2,3\}$. There are constants $\kappa>0$ and $\delta_0\in(0,1)$ such that for every even $L$, every $h$ with $(4^d+1)\sqrt V\le h\le\delta_0V$, and every $0\le k\le\kappa\,\delta^{(d+2)/d}$, every ground state of $H_k$ in
$\mathcal H_h$ has total spin $\Smax$.
\end{theorem}

For $k=0$ this is Misaki's theorem \cite[Theorem~1.1]{Misaki}. The operator $H_k$ is the $t$--$J$ model in the form that contains the term $-\tfrac14n_xn_y$.
We also need the grand-canonical form of the theorem, which controls all numbers of holes at once (Theorem~\ref{thm:grand}).

\subsection{Ideas of the proof}
\emph{From finite $U$ to exchange (Section~\ref{sec:finiteU}).} A hop that creates a doubly occupied site sees only the singlet on its bond. Completing a square gives the inequality
$H_{1,U}\ge\Kin-(32d/U)\sum_bP_b+(U/2-3d)\sum_xn_{x\up}n_{x\dn}$ in the full Fock space, where $\Kin$ moves holes only. All error terms vanish on saturated states.
The doubly occupied sites are then removed one at a time. Each of them is replaced by one electron, so the number of holes in the comparison state grows, and here the grand-canonical theorem is needed.

\emph{Why the exchange is harmless (Section~\ref{sec:exchange}).} Misaki's proof excludes a minimizer with lower spin by two incompatible bounds. Write $\mu=a^2$ for the chemical potential, so that $a^d$ is of order $\delta$.
The gap between the two bounds is of order $a^{2d+2}D_R$, where $D_R$ is the singlet weight of all pairs at distance at most $R\approx1/a$. The exchange term costs at most $k$ times the singlet weight $D_1$ of neighbors,
and $D_1\le C a^{d}D_R$. So an exchange $k\le\kappa a^{d+2}$ fits into the gap. This is the exponent in Theorem~\ref{thm:main}.
There is no short way to use the theorem at $U=\infty$ as a black box: two large domains of opposite spin cost only surface energy, so there is no gap proportional to the spin deficit. The estimates have to be repeated with the new term.

\emph{Formal verification (Section~\ref{sec:lean}).} Misaki's proof is published as a Lean library. We changed the energy functional in this library and adapted every lemma that used the old one. The computer-assisted bounds of \cite[Section 6]{Misaki} enter our proof unchanged.

\section{Notation}\label{sec:notation}
We take $t=1$ in Sections~\ref{sec:finiteU} and \ref{sec:exchange}, except in Section~\ref{sec:below}. On an even box the substitution $c_{xs}\mapsto(-1)^{\abs x}c_{xs}$ turns $t$ into $-t$ and commutes with the spin operators, so the sign of $t$ does not matter. The factor $\abs t$ follows by scaling.
We also assume $L\ge4$ from now on, so that every site has $2d$ different neighbors. In Theorems~\ref{thm:main} and \ref{thm:exchange} this follows from $(4^d+1)\sqrt V\le h\le V$.

States are vectors in the Fock space of electrons on $\TT$. We write $\ip\cdot\cdot$ for the real part of the inner product and $\norm\cdot$ for the norm. For a site $x$ let
\[q_x=(1-n_{x\up})(1-n_{x\dn}),\qquad e_x=n_{x\up}n_{x\dn},\qquad s_x=1-q_x-e_x\]
be the projections on ``vacant'', ``doubly occupied'' and ``singly occupied''. For an ordered pair of neighbors put $T_{xy}=\sum_s\cd_{xs}c_{ys}$, so an electron hops from $y$ to $x$, and $T=\sum_{(x,y)}T_{xy}$ over ordered pairs. Further
\[\Xis(f)=\sum_b\norm{P_bf}^2,\qquad W(f)=\sum_x\norm{e_xf}^2.\]
$\Xis(f)$ is the singlet weight on bonds, $W(f)$ the weight of doubly occupied sites.

\section{From finite repulsion to a weak exchange}\label{sec:finiteU}

\subsection{Four kinds of hops}\label{sec:hops}
The hop $T_{xy}$ adds an electron at $x$ and removes one at $y$. So after the hop $x$ is singly or doubly occupied, and $y$ is singly occupied or vacant. This gives
\begin{equation}\label{eq:four}
\ip{T_{xy}f}{f}=\underbrace{\ip{T_{xy}f}{s_xq_yf}}_{\text{a hole moves}}+\underbrace{\ip{T_{xy}f}{e_xq_yf}}_{=:A_{xy}(f)}+\underbrace{\ip{T_{xy}f}{s_xs_yf}}_{=A_{yx}(f)}+\underbrace{\ip{T_{xy}f}{e_xs_yf}}_{=:B_{xy}(f)} .
\end{equation}
In the third term the hop destroys a doubly occupied site at $y$. It is the adjoint of the creation of this site by $T_{yx}$, and $T_{yx}s_xs_y=e_yq_xT_{yx}$, so the term equals $A_{yx}(f)$. Let
\[\Kin(f)=\sum_{(x,y)}\ip{T_{xy}\,q_xs_yf}{s_xq_yf}\]
be the energy of the moving holes. It equals the sum of the first terms in \eqref{eq:four}, because $T_{xy}q_xs_y=s_xq_yT_{xy}$.

\begin{lemma}\label{lem:make}
For neighbors $x,y$ and every $f$,
\[\norm{e_xq_yT_{xy}f}^2\le 2\norm{P_{xy}f}^2,\qquad \norm{e_xs_yT_{xy}f}^2\le\norm{e_yf}^2.\]
\end{lemma}
\begin{proof}
The state $e_xq_yT_{xy}f$ depends only on the part of $f$ in which $x$ and $y$ are singly occupied with opposite spins. Let $f_1$ and $f_2$ be the amplitudes of $f$ at the two arrangements $\cd_{x\dn}\cd_{y\up}$ and $\cd_{x\up}\cd_{y\dn}$, in this order of the operators, with the other sites fixed.
The two hops into $x$, with spin up from the first and spin down from the second arrangement, lead to the same state and have opposite signs, so the amplitude is $\pm(f_1-f_2)$.
On the other hand, $P_{xy}f$ has the amplitudes $\pm\tfrac12(f_1-f_2)$ at the two arrangements. This gives the first claim, with equality.
In the second claim the spin of the electron left at $y$ determines the spin that hops, so each amplitude of the left side is, up to a sign, one amplitude of $e_yf$, and different ones come from different ones.
\end{proof}

\begin{proposition}\label{prop:hop}
For every $f$ and every $\varepsilon>0$,
\[\ip{Tf}{f}\ \ge\ \Kin(f)-\frac8\varepsilon\,\Xis(f)-(2d\varepsilon+3d)\,W(f).\]
\end{proposition}
\begin{proof}
By Cauchy--Schwarz and Lemma~\ref{lem:make}, $2A_{xy}(f)\ge-\tfrac4\varepsilon\norm{P_{xy}f}^2-\varepsilon\norm{e_xf}^2$ and $B_{xy}(f)\ge-\norm{e_yf}^2-\tfrac12\norm{e_xf}^2$.
Sum \eqref{eq:four} over the ordered pairs. Each bond occurs twice and each site has $2d$ neighbors. The constants are not optimal, they are those of the formal proof.
\end{proof}

With $\varepsilon=U/(4d)$ we get, since $\ip{H_{1,U}f}f=\ip{Tf}f+U\,W(f)$,
\begin{equation}\label{eq:k2}
\ip{H_{1,U}f}{f}\ \ge\ \Kin(f)-k\,\Xis(f)+\Bigl(\frac U2-3d\Bigr)W(f),\qquad k=\frac{32d}U .
\end{equation}

\begin{remark}
A lower bound in the full Fock space that keeps the infinite-$U$ part intact was proved before for two holes in two dimensions \cite[Theorem~4.3]{MisakiTwo}. There the error is at most $512\,m/(1+U)$ for states with $m$ down spins and norm $1$.
For positive hole density we need an error that vanishes on all saturated states and that is invariant under spin rotations. In \eqref{eq:k2} this is the singlet weight $\Xis(f)$.
\end{remark}

\subsection{Removing the doubly occupied sites}
Let $E_k(j)$ be the lowest eigenvalue of $H_k$ in $\mathcal H_j$, for $0\le j\le V$.

\begin{proposition}\label{prop:fill}
Let $k\ge0$, and let $G,\nu$ be real numbers with $E_k(j)+\nu j\ge G$ for all $0\le j\le V$. Then every state $f$ with $V-h$ electrons satisfies
\[\Kin(f)-k\,\Xis(f)+\nu\bigl(h\norm f^2+W(f)\bigr)\ \ge\ G\norm f^2 .\]
\end{proposition}
Here $h\norm f^2+W(f)$ is the expected number of vacant sites, because a state with $V-h$ electrons and $m$ doubly occupied sites has $h+m$ vacant sites.
\begin{proof}
Let $f$ have doubly occupied sites only in a set $S$. We use induction on the size of $S$, for all $h$ at once.

If $S$ is empty, then $f\in\mathcal H_h$, $W(f)=0$ and $\Kin(f)-k\Xis(f)=\ip{H_kf}f\ge E_k(h)\norm f^2$. This is the claim.

Otherwise choose $z\in S$ and write $f=u+v$ with $u=e_zf$ and $v=(1-e_z)f$. Every term $T_{xy}q_xs_y$, $s_xq_y$, $P_b$, $e_x$ either commutes with $e_z$ or vanishes on $u$. Hence all four quantities $\Kin$, $\Xis$, $W$ and $\norm\cdot^2$ are sums
of their values at $u$ and $v$. The state $v$ has doubly occupied sites only in $S\setminus\{z\}$, so the claim holds for $v$.

Put $g=c_{z\dn}u$. In $g$ the site $z$ is occupied by one electron with spin up. We compare $g$ with $u$.
\begin{itemize}[leftmargin=1.4em]
\item $\norm g=\norm u$, because $n_{z\dn}u=u$.
\item $\Kin(g)=\Kin(u)$. For bonds that do not contain $z$, $c_{z\dn}$ commutes with $T_{xy}$, $q_x$, $s_y$ and so on, and $\ip{c_{z\dn}u_1}{c_{z\dn}u_2}=\ip{u_1}{u_2}$ if $e_zu_1=u_1$. For bonds that contain $z$ both sides are zero:
in $u$ the site $z$ is neither vacant nor singly occupied, and in $g$ it is never vacant.
\item $\Xis(g)\ge\Xis(u)$. For bonds without $z$ the two terms are equal, and for bonds with $z$ we have $P_bu=0$.
\item $W(u)=W(g)+\norm u^2$.
\end{itemize}
The state $g$ has $V-h-1$ electrons and doubly occupied sites only in $S\setminus\{z\}$. If $g\ne0$, then $u$ has at least two electrons, so $h+1<V$. The induction hypothesis with $h+1$ in place of $h$ gives
\[\Kin(u)-k\,\Xis(u)+\nu\bigl(h\norm u^2+W(u)\bigr)\ge\Kin(g)-k\,\Xis(g)+\nu\bigl((h+1)\norm g^2+W(g)\bigr)\ge G\norm u^2 .\]
Add the inequality for $v$.
\end{proof}

\subsection{The comparison}\label{sec:comparison}
\begin{theorem}\label{thm:compare}
Let $L\ge4$, $0\le h\le V$, $U>10d$, $k=32d/U$ and $0\le\mu$. Suppose that
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item every ground state of $H_k$ in $\mathcal H_h$ has spin $\Smax$, and
\item $E_k(h)+(2d-\mu)h\le E_k(j)+(2d-\mu)j$ for all $0\le j\le V$.
\end{enumerate}
Then every ground state of $H_{1,U}$ with $V-h$ electrons has spin $\Smax$ and contains no doubly occupied site, and the ground state energy is $E_k(h)$.
\end{theorem}
\begin{proof}
By \eqref{eq:k2} and Proposition~\ref{prop:fill} with $\nu=2d-\mu$ and $G=E_k(h)+\nu h$, every state $f$ with $V-h$ electrons satisfies
\begin{equation}\label{eq:final}
\ip{H_{1,U}f}f\ \ge\ E_k(h)\norm f^2+\Bigl(\frac U2-5d\Bigr)W(f).
\end{equation}
By (i) there is a ground state $g$ of $H_k$ in $\mathcal H_h$ with all spins up. In $g$ there is no singlet and no hop creates a doubly occupied site. So $\ip{H_{1,U}g}g=\ip{H_kg}g=E_k(h)\norm g^2$, and $E_k(h)$ is the ground state energy of $H_{1,U}$.
Let $f$ be any ground state, $\norm f=1$. By \eqref{eq:final}, $W(f)=0$, that is $f\in\mathcal H_h$. Then $E_k(h)=\ip{H_{1,U}f}f=\ip{H_\infty f}f=\ip{H_kf}f+k\,\Xis(f)\ge E_k(h)+k\,\Xis(f)$.
So $f$ is a ground state of $H_k$, and has spin $\Smax$ by (i).
\end{proof}

\subsection{Below the threshold}\label{sec:below}
\begin{proof}[Proof of Proposition~\ref{prop:optimal}]
Here $t\ne0$ is arbitrary. Divide the box into two halves with $\frac L2L^{d-1}$ sites each. Cover the first half with $V/4$ disjoint pairs of neighbors, and put two electrons on each pair, in the ground state of the Hubbard model on this pair. Its energy is
\[\tfrac12\bigl(U-\sqrt{U^2+16t^2}\bigr)\ \le\ -\min\bigl(\abs t,\,t^2/U\bigr),\]
where $t^2/U=\infty$ for $U=0$. Put $V/2-h$ electrons with spin up in the second half, in the state of lowest energy for the hops inside this half. The number of electrons on each pair and in the second half is fixed, so the expectation of every hop between different pairs or between the two halves is zero.

The second half is open in direction $1$, with $L/2$ sites, and periodic in the other directions. So the energy levels of one electron in it are $2t\sum_i\cos\theta_i$ with
\[\theta_1=\frac{\pi k_1}{L/2+1},\quad1\le k_1\le\tfrac L2,\qquad\theta_i=\frac{2\pi k_i}L,\quad1\le k_i\le L\quad(i\ge2).\]
Their sum is zero, and they are symmetric about zero, because $L$ is even. So the energy of the second half is obtained by adding, over $h$ vacant modes $k$,
\[-2\abs t\sum_i\cos\theta_i\ \le\ -2d\abs t+\abs t\sum_i\theta_i^2 .\]
Let $\gamma=16d\pi^2$. We take $\delta_1\le2^{-d}$ and so small that $4\gamma\delta_1^{(d+2)/d}<1$. Then $h\le(L/2)^d$, and we can choose the $h$ modes with $k_i\le m=\lceil h^{1/d}\rceil$, because $m\le L/2$.
Every $\theta_i$ is at most $2\pi m/L$, and $m\le2h^{1/d}$. So the last sum is at most $4d\pi^2m^2/L^2\le\gamma\delta^{2/d}$. The whole state has at most the energy
\[-\frac V4\min\bigl(\abs t,t^2/U\bigr)-2d\abs t\,h+\gamma\abs t\,\delta^{(d+2)/d}V .\]
A state with spin $\Smax$ has no doubly occupied site, and its energy is that of free fermions without spin with $h$ vacant momenta. So it is at least $-2d\abs t\,h$.
Let $c=1/(8\gamma)$. If $U\le c\abs t\,\delta^{-(d+2)/d}$, then $t^2/U\ge8\gamma\abs t\,\delta^{(d+2)/d}$, and by the choice of $\delta_1$ also $\abs t>4\gamma\abs t\,\delta^{(d+2)/d}$. So the energy of our state is less than $-2d\abs t\,h$, and no state with spin $\Smax$ is a ground state.
\end{proof}

\section{The exchange term in the proof at infinite repulsion}\label{sec:exchange}
In this section all states have no doubly occupied site. Let $\mu=a^2$ be the chemical potential and $k=\kappa a^{d+2}$ with $0\le\kappa\le1$, where $\kappa$ may depend on $a$. Put
\[G_k=\min_{0\le j\le V}\bigl(E_k(j)+(2d-\mu)j\bigr),\]
where $E_k(j)$ is the lowest eigenvalue of $H_k$ in $\mathcal H_j$, as before. In the application $a^d$ is of the order of the hole density, and $1/a$ is of the order of the mean distance of the holes.
\begin{theorem}\label{thm:grand}
Let $d\in\{2,3\}$. There are $\kappa_0,a_0>0$ such that for even $L$, $0<a\le a_0$, $a^2L\ge2$ and $0\le k\le\kappa_0a^{d+2}$ the following holds. If $h$ minimizes $E_k(j)+(2d-a^2)j$ over $0\le j\le V$, then every ground state of $H_k$ in $\mathcal H_h$ has spin $\Smax$.
\end{theorem}
Suppose that a minimizer with lower spin exists. By spin symmetry there is one, called $f$ from now on, with $\norm f=1$ and $S^+f=0$. For a state $g$ with $n$ holes let
\begin{equation}\label{eq:excess}
\mathcal E(g)=\ip{H_\infty g}g+(2d-\mu)n\norm g^2-G_k\norm g^2-k\,\Xis(g)\ \ge\ 0 .
\end{equation}
This is the excess energy of $g$. In \cite{Misaki} it is used with $k=0$. Section~\ref{sec:where} lists every place at which the proof uses the energy of $f$. The sections after it treat these places for $k>0$ and prove what is new. For $r\ge1$ let
\[D_r(g)=\sum_x\sum_{\abs{z-x}_\infty\le r}\norm{P_{xz}g}^2,\qquad C_r(g)=\sum_{u}\sum_x\sum_{\abs{z-x}_\infty\le r}\norm{q_{x+u}P_{xz}g}^2,\]
where $P_{xz}$ is the singlet projection for any two sites, $P_{xx}=0$, and $u$ runs over the $2d$ steps to a neighbor.

\subsection{Where the energy of \texorpdfstring{$f$}{f} enters}\label{sec:where}
The energy occurs twice in the definition of $f$: $f$ is an eigenvector, $H_kf=E_k(h)f$, and $h$ is a minimizer. Table~\ref{tab:energy} lists all places in the proof at which one of these two facts is used directly, and what the exchange changes there.
We can say ``all'' because the proof is formal: the definition of a minimizer is called \texttt{Counterexample} in the library, and the table contains every theorem in the proof of Theorem~\ref{thm:grand} that uses one of these two parts of it directly.
Every other statement about $f$ is derived from the entries of the table, from $\norm f=1$, $S^+f=0$ and the fact that the spin of $f$ is not $\Smax$. All other estimates in the library hold for arbitrary states without doubly occupied sites, or do not involve states at all.
\begin{table}[h]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Applied to & Used for & Change by the exchange & Name in Lean\\
\midrule
\multicolumn{4}{@{}l}{\emph{$h$ is a minimizer}}\\
any state $g$ & $\mathcal E(g)\ge0$, Lemma~\ref{lem:dilution}, cutoffs & $-k\,\Xis(g)$ is part of $\mathcal E(g)$ & \texttt{variation}\\
saturated states & $G_k\le F(\mu)$ & none & \texttt{free\_bound}\\
\multicolumn{4}{@{}l}{\emph{$f$ is an eigenvector}}\\
$f$ & total energy, Section~\ref{sec:energy} & $+k\,\Xis(f)$ & \texttt{grand\_eq}\\
$q_xf$ & hops near one hole & none & \texttt{local}\\
$P_{ij}f$, $q_zP_{ij}f$ & contact bound, Section~\ref{sec:contact} & a pair moves by one step & \texttt{label\_le}, \texttt{label\_row}\\
$\mathcal S_S^{1/2}f$, $\Pi_Sf$ & tiles, Section~\ref{sec:tiles} & $\le3k\,N_S(b;f)$ for each $b$ & \texttt{spin\_cost}, \texttt{excited\_cost}\\
$\chi\,\sigma\,\Pi_Rf'$ & few down spins, Section~\ref{sec:scene} & Proposition~\ref{prop:scene} & \texttt{Twirl.orbit\_fine}\\
$\Pi_Rf$ and $\Pi_Uf$ & nested boxes, Section~\ref{sec:scene} & none & \texttt{Collar.orthogonal}\\
$\mathbf 1[n_Z\ge M]\,\Pi_Rf$ & many holes, Section~\ref{sec:scene} & \eqref{eq:event} & \texttt{Board.event\_energy}\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{All direct uses of the energy of $f$. Names without a prefix belong to the namespace \texttt{Nagaoka.Counterexample}, the others to \texttt{Nagaoka}.}\label{tab:energy}
\end{table}
For $q_xf$ there is no error, because filling the hole at $x$ keeps all singlets: $\ip{\sum_bP_bf}{q_xf}\le\Xis(\cd_{x\up}q_xf)$. The operation of Section~\ref{sec:mode} uses only $\mathcal E\ge0$.

\emph{Large boxes.} Of the states in the lower part of the table that belong to a box, only the tiles and the events occur on boxes whose radius $s$ is much larger than $1/a$. Only bonds that cross a boundary contribute to their errors. After the sum over all positions of a box of radius $s$, the hopping error of the tiles is at most $C\,s^{d-1}C_{3s}(f)\le C\,s^{d-1}a^dD_{3s}(f)$,
and the exchange error is at most $C\,s^{d-1}k\,D_{3s}(f)$, with constants that do not depend on $s$. So the exchange is smaller by the factor $\kappa a^2$ on all scales at once.
The localized states $\chi\,\sigma\,\Pi_Rf'$ are used only for $s\le A/a$, where $A$ is fixed before $a$ is chosen small (this is a hypothesis of \texttt{Twirl.local\_sea}). Since $ar\ge1$, the number $X$ in Section~\ref{sec:scene} is then at most $A$. It does not grow with the scales of \cite[Section~7.3]{Misaki}.

\emph{The inequality for local peaks.} The argument over all scales in \cite[Section~7.3]{Misaki} uses a ``local energy-cost inequality'' for ``clean peaks''. This is not an inequality for $\mathcal E$, and it does not involve $f$. It holds for every state $g$ without doubly occupied sites that satisfies $S^+g=0$, has $j>0$ down spins, all of them in one box $U$, and has at most $s^d/4$ holes in every box of radius $3s$ around a point of $U$, for all $s$ in a range of scales that ends at the radius of $U$ (\texttt{peak\_bill}).
It bounds from below a quadratic expression in $g$, with kernels that come from the filters in Section~\ref{sec:energy}, by a negative multiple of the singlet weight of $g$ in $U$ and of terms with holes. The operators $H_\infty$ and $H_k$ do not occur, so there is no exchange term that it has to beat.
The inequality is then applied to the components of $\Pi_Uf$, and the right sides are summed over all $U$ with the bounds of Proposition~\ref{prop:contact}, with Misaki's Theorem~3.3 and with the events. So the proof never compares the kinetic energy of a down spin that is spread over a large box with its exchange energy.
The following picture, which is not used in the proof, shows why the size of the box does not matter. Take the saturated ground state in which the holes occupy the lowest momenta, with hole density of order $a^d$, and spread one down spin over it with a real amplitude $\psi$.
The singlet weight of the bond $\{x,y\}$ is at most $\tfrac12\abs{\psi(x)-\psi(y)}^2$, and the hops of the holes over this bond cost an amount of order $a^d\abs{\psi(x)-\psi(y)}^2$.
Both depend on the differences of $\psi$ only, so the exchange is smaller by the factor $\kappa a^2$ for every $\psi$.

\emph{Other theorems of \cite{Misaki} about minimizers.} Theorem~3.3 is used (\texttt{triple\_trace}). Its proof uses the contact bound, the tiles and the cutoffs, and holds with exchange. Theorem~4.5 and the equations for minimizers in \cite[Section~5]{Misaki} are not used in the proof of saturation.

\subsection{Filling holes never removes a singlet}\label{sec:dilution}
For a function $\rho$ on $\TT$ with values in $[-1,1]$ let
\[\mathcal F_\rho(g)=(2d-\mu)\sum_x\rho(x)^2\norm{q_xg}^2+\sum_{(x,y)}\rho(x)\rho(y)\ip{T_{xy}g}g .\]
This is the energy of $g$ after the holes at $x$ have been filled with spin-up electrons with probability $1-\rho(x)^2$.
\begin{lemma}[Dilution]\label{lem:dilution}
For every $g$ with $n\le V$ holes, $\mathcal F_\rho(g)\ \ge\ G_k\norm g^2+k\,\Xis(g)$.
\end{lemma}
\begin{proof}
For $k=0$ this is proved in \cite{Misaki} by filling one site after the other. For a site $x$ and $s^2+\tau^2=1$ put $g'=(1-q_x)g+\tau q_xg$ and $g''=s\,\cd_{x\up}q_xg$. Norms and the forms $\mathcal F$ of $g'$ and $g''$ add up to those of $g$ with the new weight.
It is enough to show $\Xis(g')+\Xis(g'')\ge\Xis(g)$. Take a bond $b$. If $x\notin b$, then $P_b$ commutes with $q_x$ and $\cd_{x\up}$, and the two terms add up to $\norm{P_bg}^2$. If $x\in b$, then $P_bq_x=0$, so already $P_bg'=P_bg$.
\end{proof}
The cutoff estimates of \cite{Misaki} keep their constants, with the new meaning of $\mathcal E$. Cutoffs in the position of the holes use Lemma~\ref{lem:dilution} for the complementary part.
Cutoffs in the number of holes in a region are functions of the set of vacant sites. They commute with every $P_b$ and divide $\Xis(g)$ exactly between the two parts, so only the hopping error of \cite{Misaki} remains.

\subsection{Tiles}\label{sec:tiles}
For a self-adjoint operator $A$ that preserves the number of holes and a bond $b$ let $\tau_b(A;g)=\ip{P_bg}{A^2g}-\norm{P_bAg}^2$. Since $H_kf=E_k(h)f$,
\begin{equation}\label{eq:toll}
\mathcal E(Af)=\mathcal E^{\mathrm{hop}}(A;f)+k\sum_b\tau_b(A;f),\qquad \mathcal E^{\mathrm{hop}}(A;f)=\ip{H_\infty Af}{Af}-\ip{H_\infty f}{A^2f}.
\end{equation}
The expression $\mathcal E^{\mathrm{hop}}$ is the one that is bounded in \cite{Misaki}. Its bounds use only how $A$ commutes with the hops, not that $f$ is an eigenvector.
\begin{lemma}\label{lem:toll}
Let $A,B$ be self-adjoint and commuting, let $B$ commute with $P_b$, and let $Y=A-B$. Then
\[\tau_b(A;g)=\ip{Yg}{YP_bg}-\norm{P_bYg}^2\le\tfrac12\norm{Yg}^2+\tfrac12\norm{YP_bg}^2 .\]
\end{lemma}
\begin{proof}
Insert $A=B+Y$ in both terms. All products that contain $B$ cancel.
\end{proof}
For a set $S$ of sites let $\mathcal S_S=\sum_{x,y\in S}P_{xy}$, $A=\mathcal S_S^{1/2}$ or $A=\Pi_S$, the projection on $\mathcal S_S\ne0$, that is on states in which the electrons in $S$ do not have maximal spin. Let
\[N_S(b;g)=\sum_{z\in S}\bigl(\norm{P_{xz}g}^2+\norm{P_{yz}g}^2\bigr),\qquad b=\{x,y\}.\]
\begin{lemma}\label{lem:tile}
$\tau_b(A;g)=0$ if both or none of the ends of $b$ lie in $S$. Otherwise $\tau_b(A;g)\le3N_S(b;g)$.
\end{lemma}
\begin{proof}
In the first case $A$ commutes with $P_b$. Let $x\in S$, $y\notin S$, and let $B$ be the operator $A$ for the set $S\setminus\{x\}$. It commutes with $A$ and with $P_b$. Moreover, $\norm{Yg}^2\le2\sum_{z\in S}\norm{P_{xz}g}^2$ for every $g$. To see this, note that $\mathcal S_S-\mathcal S_{S\setminus\{x\}}=2\sum_{z\in S}P_{xz}$.
For $A=\mathcal S_S^{1/2}$ use $(A-B)^2\le A^2-B^2$, which holds for commuting $A\ge B\ge0$. For $A=\Pi_S$ we have $B\le A$, because electrons with maximal spin in $S$ also have maximal spin in $S\setminus\{x\}$. So $Y$ is a projection, $\mathcal S_{S\setminus\{x\}}=0$ on its range, and there $\mathcal S_S\ge2$.
The triangle inequality for singlets gives $\norm{P_{xz}P_{xy}g}^2\le2\norm{P_{xz}g}^2+2\norm{P_{yz}g}^2$. Use Lemma~\ref{lem:toll}.
\end{proof}
The hopping error at the same bond has the form $\sum_{z\in S}\norm{q_xP_{yz}g}^2$. Its sum over all positions of a tile of radius $r$ is at most $Cr^{d-1}C_{3r}(f)\le Cr^{d-1}a^dD_{3r}(f)$, by the contact bound below.
The exchange adds $Cr^{d-1}k\,D_{3r}(f)$. This is smaller by the factor $\kappa a^2$, on every scale $r\ge1/a$.

\subsection{Marked pairs and the contact bound}\label{sec:contact}
Let $B_r(z)$ be the box of radius $r$ around $z$.
\begin{proposition}\label{prop:contact}
Let $L$ be even and $a^2L\ge2$, as in Theorem~\ref{thm:grand}, and let $\kappa\colon(0,\infty)\to[0,\kappa_1]$ be a function with $\kappa(a)\to0$ as $a\to0$, where $\kappa_1$ is the number in \eqref{eq:cap}. There are constants $a_0$ and $C$, which depend only on $d$ and on this function, such that for $k=\kappa(a)a^{d+2}$, $a\le a_0$ and $1/a\le r\le L$
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $C_r(f)\le C a^dD_r(f)$,
\item $D_1(f)\le C r^{-d}D_r(f)$,
\item $D_s(f)\le C(s/r)^{d+2}D_r(f)$ for every $s\ge r$,
\item $\sum_z\sum_{x\in B_r(z)}\norm{q_x\Pi_{B_r(z)}f}^2\le C a^d\,r^dD_r(f)$.
\end{enumerate}
\end{proposition}
For $k=0$ these are results of \cite{Misaki}: (i) is Theorem~3.2, (ii) and (iii) are described in Sections~1.3 and 3.3 and proved for every minimizer in the library, and (iv) is in the library too. Theorem~3.4(2) states (ii) and (iii) for some minimizers only. We begin with (i).
It is obtained from the eigenvalue equation for the components $P_{ij}f$, by an iteration with exponential weights in the distance of $i$ and $j$ and Gaussian weights in the distance of the vacant site from $i$.
With exchange the equation for $P_{ij}f$ has the additional error $k\sum_b\bigl(\ip{P_{ij}f}{P_bf}-\norm{P_bP_{ij}f}^2\bigr)$. A bond $b$ that does not meet $\{i,j\}$ contributes zero, since then $P_b$ and $P_{ij}$ commute.
For the at most $4d$ other bonds the triangle inequality for singlets bounds the error by
\[k\Bigl(6d\,\norm{P_{ij}f}^2+\sum_u\bigl(\norm{P_{i+u,j}f}^2+\norm{P_{i,j+u}f}^2\bigr)\Bigr).\]
So the exchange only moves a marked pair by one step, with rate $k\le\kappa a^{d+2}$. In one step the exponential weight changes by a bounded factor, and a Gaussian weight is at most a constant times the Gaussian weight of twice the variance. The iteration already allows such errors with rate $a^2$. It goes through with larger constants.
The bounds (ii) to (iv) use the energy of $f$ only through (i), the cutoffs of Section~\ref{sec:dilution} and the tile bounds of Section~\ref{sec:tiles}, so they hold with exchange as well.
The proof of (iii) also needs $2h\le V$. This follows for small $a$ from $h\le C(aL)^d$, which is shown at the beginning of Section~\ref{sec:energy} from \eqref{eq:total}, \eqref{eq:cap} and the exclusion principle, without Proposition~\ref{prop:contact}.
Section~\ref{sec:kappa} explains why $\kappa$ may be taken as a function of $a$ here.

\subsection{Localized states with few down spins}\label{sec:scene}
The multiscale part of \cite{Misaki} uses $A=\chi\,\sigma\,\Pi_R$ for two concentric boxes $R\subset U$, where $\chi$ projects on at most $J$ down spins in $U$, and $\sigma$ is a function of the number of holes in $U$ with values in $[0,1]$ that vanishes if there are more than $\beta/2$ holes. The average $\langle\cdot\rangle$ is taken over the normalized states $(S^-)^if$ of the multiplet of $f$, with equal weights.
\begin{proposition}\label{prop:scene}
Let $2\abs R\le\abs U$, let no neighbor of $R$ lie outside $U$, and let $\beta\ge2$ and $4\beta+2(J+3)\le N\le\abs R$. Then
\[N^2\langle\tau_b(A;\cdot)\rangle\le\begin{cases}48(J+1)\,N_R(b;f)&\text{if $b$ crosses the boundary of $R$,}\\ 16(J+3)\,N_U(b;f)+8(J+2)(J+3)\norm{\Pi_Rf}^2&\text{if $b$ crosses the boundary of $U$,}\\0&\text{otherwise.}\end{cases}\]
\end{proposition}
\begin{proof}
Factors of $A$ that commute with $P_b$ can be moved into the state.

\emph{The bond crosses the boundary of $R$.} Then $\tau_b(A;f')=\tau_b(\Pi_R;g)$ with $g=\chi\sigma f'$. In $g$ most sites of $U$ are occupied, and for such states $\norm{Yg}^2\le(16/N)\sum_{z\in R}\norm{P_{xz}g}^2$ (\texttt{sparse\_insert}). This gives $N\tau_b\le24N_R(b;g)$ as in Lemma~\ref{lem:tile}.
The average over the multiplet gains a second factor: $N\langle\norm{P_{xz}\chi\sigma f'}^2\rangle\le2(J+1)\norm{P_{xz}f}^2$ (\texttt{screen\_mean}).

\emph{The bond crosses the boundary of $U$.} Then $\tau_b(A;f')=\tau_b(\chi;g)=\ip{P_b(1-\chi)g}{\chi g}$ with $g=\sigma\Pi_Rf'$. Since $P_b$ changes the number of down spins in $U$ by at most one, only arrangements with one down spin in $b$ and at most $J+1$ down spins in $U$ contribute, and
$2\tau_b(\chi;g)\le\sum_{x\in b}\norm{n_{x\dn}\chi'g}^2$ with $\chi'$ the projection for $J+1$. Let $K=\sigma\Pi_R$. The bound for one marked down spin in \cite{Misaki} (\texttt{near\_sub\_avg}) holds for every operator $K$ that commutes with the total spin and whose range has at most $\beta/2$ holes in $U$. It contains the singlet weight $\sum_{z\in U}\norm{P_{xz}Kf}^2$ with $x\in b$.
Here $K$ commutes with $\sum_{z\in U}P_{xz}$, because no end of $b$ lies in $R$, and $\norm K\le1$. So this weight is at most $\sum_{z\in U}\norm{P_{xz}f}^2$, and the claim follows.
\end{proof}
Now let $R=B_r(z)$ and $U=B_s(z)$ with $ar\ge1$, $8r\le s\le Xr$ and $3s\le L$, take $N=r^d$, and sum over all positions $z$. A bond crosses the boundary of $U$ for at most $Cs^{d-1}$ positions, so the sums of the terms with $N_R$ and $N_U$ are at most $C\,s^{d-1}D_{3s}(f)$.
For the last term we use $n_R\Pi_R\le\mathcal S_R$, where $n_R$ is the number of electrons in $R$. It follows that
\[\abs R\,\norm{\Pi_Rf}^2\ \le\ \ip{\mathcal S_Rf}f+\sum_{x\in R}\norm{q_x\Pi_Rf}^2 .\]
By Proposition~\ref{prop:contact}(iii),(iv), the sum of $\norm{\Pi_Rf}^2$ over all positions is at most $C\,D_r(f)$. Since $as\ge1$, $N^2$ times the exchange error is at most $C\,k\,a\,s^dD_r(f)$. The bound for $N^2$ times the hopping error is $C\,a^d\,a\,s^dD_r(f)$.
Here $C$ depends on $J$, on $X$ and on the ratio $N/\beta$. The proof uses $\beta=N/K_0$ with a number $K_0$ that is fixed before $a$, so $C$ does not depend on $a$. So the exchange is again smaller by the factor $\kappa a^2$.

Two further facts about nested boxes $R\subset U$, no neighbor of $R$ outside $U$, stay true word for word: $\ip{H_k\Pi_Rf}{\Pi_Uf}=E_k(h)\ip{\Pi_Rf}{\Pi_Uf}$, because each $P_b$ commutes with $\Pi_R$ or with $\Pi_U$, and the energy bound for events of the form ``at least $M$ holes in a box''.
For the latter let $Z$ be any box, let $A=\mathbf 1[n_Z\ge M]\,\Pi_R$ and $A'=\mathbf 1[n_Z\ge M-1]\,\Pi_U$, where $n_Z$ is the number of holes in $Z$, and let $m$ be the number of bonds that cross the boundary of $R$ plus the number of bonds that cross the boundary of $Z$. The bound in \cite{Misaki} is $\mathcal E(Af)\le2m\norm{A'f}^2$, but its proof gives $m\norm{A'f}^2$ for the hops.
A bond that crosses neither boundary has $\tau_b(A;f)=0$, and any other bond has $\tau_b(A;f)\le\norm{A'f}^2$ for each boundary that it crosses. So with exchange
\begin{equation}\label{eq:event}
\mathcal E(Af)\ \le\ (1+k)\,m\,\norm{A'f}^2\ \le\ 2m\norm{A'f}^2 .
\end{equation}

\subsection{Adding and removing one mode}\label{sec:mode}
The lower bound for moving exchanges, \cite[Theorem~4.6]{Misaki}, uses the contact bound, cutoffs, the localized states of Section~\ref{sec:scene}, and one further operation, which changes the number of electrons by one.
Write a state as $u=\sum_Tu_T$, where $T$ is the set of sites that carry a down spin. For every $T$ let $\varphi_T$ be a function on $\TT$ with $\norm{\varphi_T}=1$ or $\varphi_T=0$, and put
\[c_\varphi u=\sum_T\sum_x\overline{\varphi_T(x)}\,c_{x\up}u_T .\]
We assume that $\varphi_T$ vanishes on $T$ and at all neighbors of $T$. Then $c_\varphi$ and its adjoint map states without doubly occupied sites to such states, and both have norm at most $1$.
Let $S$ be a set of sites such that $\varphi_T=\varphi_{T'}$ whenever $T'$ arises from $T$ by exchanging the two ends of a bond that is not contained in $S$.
\begin{lemma}\label{lem:mode}
If $b$ is not contained in $S$, then $P_bc_\varphi=c_\varphi P_b$. Consequently, for all $u,v$,
\[\Bigl|\sum_b\bigl(\ip{P_bc_\varphi u}{v}-\ip{P_bu}{c_\varphi^{*}v}\bigr)\Bigr|\le d\,\abs S\,(\norm u^2+\norm v^2).\]
\end{lemma}
\begin{proof}
Let $b=\{x,y\}$ and $u=u_T$. If $T$ does not meet $b$, then $P_bu=0$ and $P_bc_\varphi u=0$, because a singlet needs a down spin at $x$ or $y$.
If $T$ meets $b$, then $\varphi_T$ vanishes at $x$ and at $y$, and so does $\varphi_{T'}$, where $T'$ is $T$ with the ends of $b$ exchanged. Therefore $c_\varphi$ commutes with the occupation numbers on $b$. If $b$ is not contained in $S$, then $\varphi_T=\varphi_{T'}$, so $c_\varphi$ also commutes with the exchange
of the spins on $b$, and hence with $P_b$. At most $d\abs S$ bonds are contained in $S$, and each of them contributes at most $\norm u^2+\norm v^2$.
\end{proof}
In \cite{Misaki} the inequalities $\mathcal E(c_\varphi g)\ge0$ and $\mathcal E(g-c_\varphi^{*}c_\varphi g)\ge0$ are used to show that low modes are filled with holes, also close to the down spins. If $\lambda$ is the kinetic energy of the mode, then
\[(\mu-\lambda)\norm{c_\varphi g}^2\le\mathcal E(g)+(\text{error terms of \cite{Misaki}})+7d\,\abs S\,k\,\norm g^2,\]
and similarly for $c_\varphi^{*}$. The last term is new. It comes from Lemma~\ref{lem:mode} for the pairs $(u,v)=(g,c_\varphi g)$ and $(g-c_\varphi^{*}c_\varphi g,\,c_\varphi g)$,
for which $\norm u^2+\norm v^2$ is at most $2\norm g^2$ and $5\norm g^2$.
The set $S$ is a box of radius at most $A/a$, where $A$ is fixed before $a$, so the new term is at most $7d(4A)^d\kappa\,a^2\norm g^2$. The proof in \cite{Misaki} allows an error $\theta a^2\norm g^2$ at this place, where $\theta>0$ depends on the accuracy that is wanted. If $\kappa$ depends on $a$ and $\kappa(a)\to0$, the new term is smaller than this for all small $a$. This gives the following.
\begin{proposition}\label{prop:moving}
Let $\kappa\colon(0,\infty)\to[0,\kappa_1]$ be a function with $\kappa(a)\to0$ as $a\to0$, with $\kappa_1$ from \eqref{eq:cap}. For all $K,\varepsilon>0$ there is $a_*>0$, depending only on $d,K,\varepsilon$ and this function, such that the lower bound of \cite[Theorem~4.6]{Misaki} with the error $-\varepsilon a^{2d}D_R(f)$ holds for $a\le a_*$ and $k=\kappa(a)a^{d+2}$.
\end{proposition}

\subsection{The total energy}\label{sec:energy}
Only here the exchange energy of the whole volume enters. Let $w(q)=\sum_{i=1}^d4\sin^2(\pi q_i/L)$ and
\[F(\mu)=\sum_q\min(w(q)-\mu,0).\]
This is the smallest value of $\ip{H_\infty g}g+(2d-\mu)n$ among saturated states $g$ with $\norm g=1$ and any number $n$ of holes, because these are states of free fermions. In saturated states there are no singlets, so $G_k\le F(\mu)$ for every $k\ge0$, and
\begin{equation}\label{eq:total}
\ip{H_\infty f}f+(2d-\mu)h-F(\mu)\ \le\ k\,\Xis(f).
\end{equation}
For $k=0$ the right side is zero. We have to bound the new term in two situations.

\emph{The number of holes.} At least $(aL/(16(d+1)))^d$ momenta have $w(q)\le a^2/2$ if $a\le1$, so $F(a^2)\le-\tfrac12a^2\bigl(aL/(16(d+1))\bigr)^d$. There are $dV$ bonds, so $k\,\Xis(f)\le\kappa a^{d+2}dL^d$. If
\begin{equation}\label{eq:cap}
\kappa\le\kappa_1:=\frac1{4(d+1)}\Bigl(\frac1{16(d+1)}\Bigr)^d,
\end{equation}
then half of the pressure remains. Since $\ip{H_\infty f}f+2dh\ge0$, we get
\[h\ \ge\ \tfrac14\Bigl(\frac{aL}{16(d+1)}\Bigr)^d .\]
The same inequality gives $\ip{H_\infty f}f+2dh<a^2h$. So $h>0$, and with the exclusion principle $h\le C(aL)^d$, as in \cite{Misaki}.
This step excludes the phase separation of Proposition~\ref{prop:optimal}: regions without holes gain at most $dkV$ by antiferromagnetic order, and by \eqref{eq:cap} this is at most $-\tfrac12F(\mu)$, half of what free holes gain when they fill the box.

\emph{The final comparison.} Let $R=\lceil1/a\rceil$, so $1\le aR\le2$, and
\[B_R=\frac{a^dD_R(f)}{R^{d+2}},\qquad a^{2d+2}D_R(f)=(aR)^{d+2}B_R\ge B_R .\]
Each bond is counted twice in $D_1$, so Proposition~\ref{prop:contact}(ii) gives
\begin{equation}\label{eq:base}
k\,\Xis(f)\le\tfrac k2D_1(f)\le C_0\kappa\,a^{d+2}R^{-d}D_R(f)=C_0\kappa\,(aR)^2B_R\le4C_0\kappa B_R .
\end{equation}
Misaki compares two bounds for a quantity $\Pi$, a pressure built from the one-particle density and the spin correlations of $f$, with filters near the Fermi sea. Its definition is in \cite[Section~7.1]{Misaki}, and in the library it is \texttt{Plum.pressure} with the kernel \texttt{Fig.film} and the profiles \texttt{Teak.profile} and \texttt{Teak.bulk}.
The lower bound is $\Pi\ge c\,a^{2d}D_R(f)$ for all small $a$, where $c>0$ does not depend on $a,L$ and $f$. It rests on the results of Sections~\ref{sec:dilution} to \ref{sec:mode}, with finitely many choices of $\varepsilon$ in Proposition~\ref{prop:moving}, and on estimates for free fermions, which do not involve $f$.
It also uses that $f$ is close to the Fermi sea: the number of holes missing at low momenta, weighted with $a^2-w$, and the kinetic energy at the scale $R$ are at most $CB_R$. These two bounds follow from \eqref{eq:total} as well. With exchange, \eqref{eq:base} adds at most a constant times $\kappa B_R$ to them, so only $C$ changes.
The upper bound is a consequence of \eqref{eq:total}. In the library, $a^2\Pi\le4Y$ for every number $Y\ge0$ that bounds five quantities (\texttt{Plum.compare}). One of them contains the left side of \eqref{eq:total} with the coefficient $1$ (\texttt{Spruce.residual}). The other four do not contain the total energy. They are bounded with the results of Sections~\ref{sec:dilution} to \ref{sec:mode} and because $f$ is close to the Fermi sea.
For $k=0$ the result is $a^2\Pi\le\tfrac c2B_R$. With exchange, \eqref{eq:total} and \eqref{eq:base} give
\begin{equation}\label{eq:contradiction}
c\,B_R\ \le\ c\,a^{2d+2}D_R(f)\ \le\ a^2\Pi\ \le\ \Bigl(\frac c2+C_1\kappa\Bigr)B_R .
\end{equation}
As in \cite{Misaki}, $D_R(f)>0$ because $f$ does not have maximal spin. So \eqref{eq:contradiction} is impossible if $C_1\kappa\le c/4$. The constant $C_1$ depends on the profiles, which are chosen together with $c$, and on the parameters of the kernel, which are chosen after $c$. All of them are fixed before $a$.

\subsection{The choice of \texorpdfstring{$\kappa$}{kappa}}\label{sec:kappa}
The estimates of this section are of the form ``there is a constant such that for every minimizer'', and a minimizer is a minimizer for a given $k$. So the constants may depend on $\kappa$, and it would be circular to choose $\kappa$ at the end.
The following lemma avoids this, and we do not have to follow the constants through the proof.
\begin{lemma}\label{lem:law}
Suppose that for every function $\kappa\colon(0,\infty)\to[0,\kappa_1]$ with $\kappa(a)\to0$ as $a\to0$ there is $a_0>0$ such that the conclusion of Theorem~\ref{thm:grand} holds for $0<a\le a_0$ and $k=\kappa(a)a^{d+2}$. Then Theorem~\ref{thm:grand} holds.
\end{lemma}
\begin{proof}
If Theorem~\ref{thm:grand} is false, then for every $n$ there are $a_n\in(0,1/n]$ and $\kappa_n\in[0,\kappa_1/n]$ such that its conclusion fails for $a=a_n$, $k=\kappa_na_n^{d+2}$ and some $L,h$. Pass to a subsequence along which $a_n$ is strictly decreasing.
Put $\kappa(a_n)=\kappa_n$ for these $n$ and $\kappa(a)=0$ for all other $a$. Then $\kappa(a)\to0$ as $a\to0$, but the conclusion fails for arbitrarily small $a$.
\end{proof}
Now fix a function $\kappa$ as in the lemma. A condition $\kappa(a)\le\varepsilon$ with any $\varepsilon>0$ holds for all small $a$, also if $\varepsilon$ depends on the function. Only \eqref{eq:cap} is needed for all $a$, and it holds by assumption.
So \eqref{eq:contradiction} is impossible for all small $a$. This is the assumption of Lemma~\ref{lem:law}, and Theorem~\ref{thm:grand} is proved.

In the formal proof one function is enough, and it is fixed before the proof begins. If there is a sequence $(a_n,\kappa_n)$ of counterexamples as in the proof above, the function takes the values $\kappa_n$ at $a_n$ along one such sequence and is zero elsewhere. If there is none, it is zero.

\subsection{Proof of Theorems \ref{thm:exchange} and \ref{thm:main}}
\begin{proof}[Proof of Theorem~\ref{thm:exchange}]
Let $\kappa_0$ and $a_0$ be as in Theorem~\ref{thm:grand}. We may assume $a_0\le\tfrac12$. By \cite[Lemma~2.7]{Misaki} there is $\delta_0$ such that for every $h$ with $(4^d+1)\sqrt V\le h\le\delta_0V$ there are $a\in(0,a_0]$ with $a^2L\ge2$ and a set $Q$ of $h$ momenta
with $w\le a^2$ on $Q$ and $w\ge a^2$ outside $Q$. Put $\mu=a^2$ and let $0\le k\le\kappa_0a^{d+2}$.

\emph{The number $h$ is a minimizer in Theorem~\ref{thm:grand}.} Let $h_1$ be some minimizer. By Theorem~\ref{thm:grand} its ground states are saturated, hence $G_k=E_k(h_1)+(2d-\mu)h_1\ge F(\mu)$. The saturated state in which the holes occupy the momenta in $Q$ shows
$E_k(h)+(2d-\mu)h\le\sum_{q\in Q}(w(q)-\mu)=F(\mu)$. So $h$ is a minimizer as well, and by Theorem~\ref{thm:grand} every ground state of $H_k$ in $\mathcal H_h$ has spin $\Smax$.

\emph{The size of $k$.} All momenta in $Q$ satisfy $w\le a^2$. Then $\abs{q_i}\le aL/4$ for every $i$, if $q_i$ is chosen in $(-L/2,L/2]$, and there are at most $(aL/2+1)^d\le(3aL)^d$ such momenta. So $\delta\le(3a)^d$, and $k\le3^{-(d+2)}\kappa_0\,\delta^{(d+2)/d}$ implies $k\le\kappa_0a^{d+2}$. The theorem holds with $\kappa=3^{-(d+2)}\kappa_0$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:notation} we may assume $t=1$. Let $\kappa$ and $\delta_0$ be as in Theorem~\ref{thm:exchange}, where we may assume $\kappa\le1$, let $C=32d/\kappa$, and let $U\ge C\delta^{-(d+2)/d}$. Then $k=32d/U\le\kappa\,\delta^{(d+2)/d}$, and $U>10d$ because $\kappa,\delta\le1$.
The proof of Theorem~\ref{thm:exchange} shows that $h$ and $k$ satisfy both assumptions of Theorem~\ref{thm:compare} with $\mu=a^2$. Its conclusion is Theorem~\ref{thm:main}.
\end{proof}

\section{Formal verification}\label{sec:lean}
Misaki's proof is published as a library for the proof assistant Lean~4 with its mathematical library Mathlib. We changed this library instead of writing a second proof next to it.
The Hamiltonian $H_k$, its energy and its minimum have new definitions next to the old ones. The definitions of the grand-canonical energy, of a minimizer with lower spin and of the excess energy \eqref{eq:excess} were changed and now contain the exchange.
Every lemma on the way to the final theorem that used the old definitions was adapted. Some theorems of the library that the final theorem does not need were removed.
The proofs of the results above use 2\,958 files of the library. Of these, 22 are new, 129 were changed, and 2\,807 are files of \cite{Misaki} without any change. The unchanged files include the computer-assisted bounds for the continuum integral in \cite[Section~6]{Misaki}.
Section~\ref{sec:finiteU} is new. It is formalized in the full Fock space, with doubly occupied sites.
Proposition~\ref{prop:optimal} is formalized with a slightly different trial state. Each vacancy has its own ball of radius of order $\delta^{-1/d}$, and the balls are disjoint. On pairs of neighbors outside the balls the two electrons have opposite spins that are tilted towards the singlet. The energies agree with those of Section~\ref{sec:below} up to constants.

The formal version of Theorem~\ref{thm:main} speaks only about the Hubbard model \eqref{eq:hubbard}. What it says can be checked in one file, \texttt{Challenge.lean}, which needs only Mathlib. It contains the definitions of the Fock space, the hopping, the interaction, the total spin and the singlet projection, which are those of \cite{Misaki}, and six statements without proofs:
the operators $\cd_{xs}$ and $c_{xs}$ satisfy the canonical anticommutation relations; $H_{t,U}$ is self-adjoint and commutes with the total spin; $P_{xy}$ is $n_xn_y(\tfrac14-\mathbf S_x\cdot\mathbf S_y)$ on $\mathcal H_h$; Theorem~\ref{thm:exchange}; Theorem~\ref{thm:main}; Proposition~\ref{prop:optimal}.
The file \texttt{Solution.lean} proves the same statements from the library. The formal statement of Theorem~\ref{thm:exchange} allows negative $k$ too, which is the easier case, because $-k\sum_bP_b\ge0$ vanishes on saturated states.
\begin{table}[h]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Name in Lean (namespace \texttt{Nagaoka}) & Origin\\
\midrule
Theorem~\ref{thm:main} & \texttt{hubbard\_ferromagnetism} & new\\
Proposition~\ref{prop:optimal} & \texttt{threshold\_optimal} & new\\
Theorem~\ref{thm:exchange} & \texttt{exchange\_ferromagnetism} & new\\
Theorem~\ref{thm:grand} & \texttt{FixedExclusion}, \texttt{Closure.SpinPrice.fixed\_exclusion} & changed\\
Lemma~\ref{lem:make} & \texttt{Hub.make\_mass}, \texttt{Hub.move\_mass} & new\\
Proposition~\ref{prop:hop} & \texttt{Hub.hopping\_lower} & new\\
Proposition~\ref{prop:fill} & \texttt{Hub.fill\_all} & new\\
Theorem~\ref{thm:compare} & \texttt{Hub.hubbard\_level} & new\\
Lemma~\ref{lem:dilution} & \texttt{Counterexample.dilution}, \texttt{retain\_bonds} & changed\\
Lemma~\ref{lem:toll} & \texttt{Exch.toll\_diff}, \texttt{Exch.toll\_diff\_le} & new\\
Lemma~\ref{lem:tile} & \texttt{Exch.weigh\_toll}, \texttt{Exch.excited\_toll} & new\\
Proposition~\ref{prop:contact}(i),(ii) & \texttt{sharp\_contacts}, \texttt{Counterexample.reverse\_bound} & changed\\
Proposition~\ref{prop:contact}(iii),(iv) & \texttt{quadratic}, \texttt{charge\_rate} & changed\\
Proposition~\ref{prop:scene} & \texttt{Twirl.exch\_avg} & new\\
Lemma~\ref{lem:mode} & \texttt{Bath.quiet\_singlet}, \texttt{Bath.swap\_bound} & new\\
Proposition~\ref{prop:moving} & \texttt{Twirl.local\_sea} and theorems that use it & changed\\
Bounds \eqref{eq:cap}, \eqref{eq:base} & \texttt{pressure\_gap}, \texttt{Counterexample.exchange\_base} & new\\
Lemma~\ref{lem:law} & \texttt{fixed\_kappa} & new\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Where the statements of this paper are found in the formal proof. ``Changed'' means a statement of \cite{Misaki} that now includes the exchange term. In Lean, Lemma~\ref{lem:make} has the constants $4$ and $2$ in place of $2$ and $1$, and Theorem~\ref{thm:compare} is stated without the value of the ground state energy.}\label{tab:lean}
\end{table}
We compiled the library with Lean 4.36.0 and the same version of Mathlib as in \cite{Misaki}. The complete build ends without an error.
All six statements depend only on the three standard axioms of Lean. So the formal proof does not assume any result of \cite{Misaki} or of another paper.
The logs of these checks and the commands that repeat them are in the library, see Footnote~2.

\section{Discussion}\label{sec:discussion}
\emph{The transition itself.} On the scale of the holes the transition takes place at $U=c_*\abs t\,\delta^{-(d+2)/d}$ \cite{Goel2026d}. We expect that the total spin is maximal as soon as $U$ is larger than this by a fixed factor above $1$, if $\delta$ is small and there are enough holes, as in Theorem~\ref{thm:main}.
Our comparison does not reach this value, because it loses constants in Proposition~\ref{prop:hop} and in most steps of Section~\ref{sec:exchange}.

\emph{Constants.} The proof gives no values for $C$ and $\delta_0$. Lemma~\ref{lem:law} is proved by contradiction, and the constants in \cite{Misaki} are not explicit either. How large the hole density may be is open, even at $U=\infty$. It is bounded: on large square tori maximal total spin is excluded, for every $U$, at every fixed hole density from $0.24$ on \cite{Eriksson26},
and on the simple cubic lattice an instability is known above a hole density of about $0.237$ \cite{HUM97}, as reported in \cite[Section 1.1]{Misaki}.

\emph{Positive temperature.} The result concerns ground states. In three dimensions one expects ferromagnetic order at low temperature for the same $U$ and $\delta$. We prove nothing about it.

\emph{Other exchange terms.} Section~\ref{sec:exchange} uses mainly that $-k\sum_bP_b$ is a sum of local terms that vanish on saturated states, and that each term commutes with the total spin and with the positions of the holes. We expect that other weak local perturbations of this kind can be treated in the same way.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}